\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage{iftex}
\ifPDFTeX\pdfoutput=1\fi

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{papertext}{encoding=T1}
\UseMicrotypeSet[expansion]{papertext}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\usepackage{orcidlink}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{aliascnt}

\hypersetup{pdfauthor={Kevin Bogner},
  pdftitle={Two-server private information retrieval with polylogarithmic communication}}
\newcommand{\F}{\mathbb F_2}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{lemma}{lemmas}

\title[Two-server PIR with polylogarithmic communication]{%
Two-server private information retrieval\\
with polylogarithmic communication}
\DeclareRobustCommand{\authoraffiliation}{{\normalfont\small COSIC, KU Leuven, Belgium}}
\DeclareRobustCommand{\authoremail}{{\normalfont\small\texttt{kevin.bogner@kuleuven.be}}}
\author[Kevin Bogner]{Kevin Bogner\,\orcidlink{0009-0003-5167-7177}\\
  \authoraffiliation\\
  \authoremail}

\begin{document}

\begin{abstract}
We give a one-round protocol for private information retrieval
with polylogarithmic communication in the standard two-server model.
Two servers hold copies of the same $N$-bit database and do not
communicate with each other. The client sends both queries at once
and always recovers the requested bit from the two replies.
Each server sees a uniform query regardless of which bit the client
requests. The two queries and the two replies together cost
$O((\log N)^6(\log\log N)^4)$ bits in the worst case.
We also give a protocol with polylogarithmic total communication
in which one server replies with a single bit.
\end{abstract}

\maketitle

\section{Introduction}

A client wants to read one bit $D_i$ of a database $D$ without
telling either of two servers which bit it wants. Both servers
hold a copy of $D$. Here is a simple way to do this. Choose a
uniform binary vector $r$ as long as the database and flip its
$i$th bit to get $r+e_i$. Send $r$ to Alice and $r+e_i$ to Bob.
Each server sees a uniform vector. Ask each for the inner product
of that vector with $D$. Adding the two bits gives
\begin{equation}
 r\cdot D+(r+e_i)\cdot D=D_i.
\end{equation}
Each server sends just one bit, but the client sends each
server $N$ bits for a database of $N$ bits.
How short can we make all four messages together?

\subsection{Two-server private information retrieval}

In two-server private information retrieval (PIR)~\cite{CGKS},
Alice and Bob do not communicate. The client sends one query to
each server before receiving either reply. Each server answers
using only its query and the database. We require perfect privacy
of the index. The distribution of each complete query must be
the same for all indices. We also require perfect correctness.
The client must recover $D_i$ for every database, index and
random tape. We count the worst-case sum of both query lengths
and both reply lengths in bits. We put no bound on local computation.

All logarithms are binary. Let $n=\max\{2,\lceil\log N\rceil\}$
for $N\ge1$. We use the following form of protocol over $\F$.
The client draws a uniform $q$-bit string $r$ and sends $r$ to
Alice and $s=\tau_i(r)$ to Bob, where $\tau_i$ is a permutation
of the $q$-bit strings. The replies $F_D(r)$ and $G_D(s)$ have
fixed lengths $\ell$ and $k$ and are linear in $D$.
The client knows both queries and computes
\begin{equation}\label{eq:protocol}
 u(s)\cdot F_D(r)+v(r)\cdot G_D(s)=D_i .
\end{equation}
The weight for each reply depends only on the opposite query.
Each query is uniform since $\tau_i$ is a permutation. The total
cost is $2q+\ell+k$ bits. The constants in our bounds are absolute.

\begin{theorem}[Polylogarithmic communication]\label{th:main}
For every $N$ there is a two-server PIR protocol of the form
\eqref{eq:protocol} with
\begin{equation}\label{eq:main}
 2q+\ell+k=O(n^6\log^4 n),\qquad
 \ell=O(n^3),\qquad k=O(n^3\log^4 n).
\end{equation}
\end{theorem}

The largest term in our estimate comes from the queries. At the
price of a larger exponent we can make Bob's reply a single bit,
as in the opening example.

\begin{theorem}[One-bit reply]\label{th:bit}
For every $N$ there is a two-server PIR protocol of the form
\eqref{eq:protocol} with $k=1$, $v(r)=1$ for every $r$ and
$2q+\ell+1=O(n^{182})$.
\end{theorem}

\subsection{Earlier bounds}

Chor, Goldreich, Kushilevitz and Sudan~\cite{CGKS} gave a
two-server protocol with $O(N^{1/3})$ bits of communication.
Dvir and Gopi~\cite{DG} used matching vectors and derivatives
to bring the cost down to $2^{O(\sqrt{n\log n})}$ bits.
Ragavan~\cite{Rag} and Ball, Podolskii and Prior~\cite{BPP}
obtained $2^{O((\log n)^2)}$ bits by different methods.
All these bounds count queries and replies and allow perfect
privacy and correctness. We reduce the exponent in the last
bound from quadratic to linear in $\log n$.

Ragavan works over $\F$ with tables indexed by subsets of the
address bits. Wang~\cite{Wang} proves that the total table cost
in that design framework is superpolynomial in $n$. We use
coefficients of polynomial powers as decoding weights. A single
coefficient can collect many monomials in the address bits.
Ball, Podolskii and Prior use a prime field for their PIR bound.
Their separate binary decoding identity also gives a one-bit
reply with $2^{O((\log n)^3)}$ total bits. In that identity
one server can send the scalar and the other the coefficient
vector. The query map is a permutation for each address.

Our bounds concern communication alone. Ball, Podolskii and
Prior also bound the server time by a polynomial in $N$.
For every fixed $\varepsilon>0$, Zyskind~\cite{Zys} gives
$O_\varepsilon(N^{1+\varepsilon})$ server time with
$2^{O_\varepsilon((\log n)^2)}$ bits of communication.
For the same range of $\varepsilon$, Liu~\cite{Liu} gives
$O_\varepsilon(\log N)$ bits per query and
$O_\varepsilon(N^\varepsilon)$ bits per answer.
For equal query lengths and equal reply lengths,
Lee~\cite{Lee} proves a lower bound of $(6-o(1))\log N$ bits
on the total. Whether $O(\log N)$ total bits suffice remains open.

\subsection{Why one polynomial suffices}

Write the desired address as the sum of two uniform shares $a+y$.
Alice receives $y$ and Bob receives $a$. Expand the desired bit
as a polynomial in the bits of $a$ with coefficients depending
on $y$. Alice could send all the coefficients, but there can be
$2^n$ of them. Instead, we move parts of this sum to Bob until
Alice has only a short list of coefficients left to send.

One example explains the difficulty. To let Bob contribute
$a_jy_i$, give Alice a mask $B_{j,i}$ and Bob the bit
\begin{equation}\label{eq:example}
 C_{j,i}=B_{j,i}+a_jy_i .
\end{equation}
Bob can now contribute $C_{j,i}$ and Alice can cancel the mask.
But if we multiply two such identities, cross terms contain both
a mask and a bit of $a$. Repeating the operation produces products
of masks. Giving each new product its own mask would make the
queries too long.

We give each row of masks extra coordinates once, at the start.
They let us express the effect of a product of masks using
polynomials that Alice knows and Bob can write in terms of a
single unknown polynomial $U_y$. A product of $d$ expressions
affine in $U_y$ uses only the $d+1$ powers of $U_y$ through
degree $d$. Bob collects all his contributions against the
coefficients of those same powers. The client knows $y$ and
can supply these coefficients when decoding.

\Cref{sec:carry} constructs these extra coordinates.
\Cref{sec:move} shows how to move one term to Bob and gives
a first protocol of cost $O(n^{13})$. To prove \Cref{th:main},
we use powers of two to reuse the same $n$ rows of masks and
a majority decoder to move many factors at once.
\Cref{sec:dyadic,sec:groups} give these two steps and
\Cref{sec:cost} counts the bits. Finally, \Cref{sec:one}
uses the first protocol twice to prove \Cref{th:bit}.

\section{Keeping products of masks in one polynomial}\label{sec:carry}

We first describe the queries and the two lists of decoding
weights. The main point is how to multiply by a mask bit without
adding a new list. We give both constructions together. They
differ in how they divide a polynomial into blocks and in which
rows they use.

\subsection{The two lists}

Embed the indices in $\F^n$ and extend the database by zeros to
a function $f\colon\F^n\to\F$. We identify an index $i$ with
its image. Choose $y$ uniformly in $\F^n$ and put $a=i+y$.
We number coordinates from $0$ to $n-1$ and write
\begin{equation}\label{eq:words}
 W(T)=\sum_{j=0}^{n-1}a_jT^j,\qquad
 U_z(Z)=\sum_{j=0}^{n-1}z_jZ^j\quad(z\in\F^n).
\end{equation}
We use $T$ for computations on Bob's share and $Z$ for products
of masks. Write $[T^v]$ for the coefficient of $T^v$ and take
out-of-range coefficients to be zero. We take the zeroth power of every
polynomial to be one.

Choose positive integers $L,d$. The weights $u(s)$ for Alice's
reply and $v(r)$ for Bob's reply in \eqref{eq:protocol} are
respectively
\begin{equation}\label{eq:lists}
 \bigl([T^v]W^e\bigr)_{0\le e\le L,\ 0\le v\le nL},
 \qquad
 \bigl([Z^v]U_y^e\bigr)_{0\le e\le d,\ 0\le v\le nd}.
\end{equation}
Each server sends one bit per entry of its list. To account for
a term, it suffices to write the term as a sum of entries of one
list times bits known to the corresponding server. The server
adds those bits in the indicated positions of its reply.
All terms use the same two lists. In particular, adding any
number of terms has no effect on the lengths of the replies.

\subsection{The complete queries}

The row labels $\rho$ and the functions $p_\rho\colon\F^n\to\F$
will be fixed in advance. First choose a block length
$b\in\{1,n+1\}$. Put $h=n+b-1$ and take $M$ to be the least
power of two strictly greater than $hd$. For $0\le e<M$
and $0\le t\le\lfloor nM/b\rfloor$ split $U_z^e$ into blocks
\begin{equation}\label{eq:blocks}
 P_{e,t}(z)=\sum_{j=0}^{b-1} Z^j[Z^{bt+j}]U_z^e,
 \qquad U_z^e=\sum_t Z^{bt}P_{e,t}(z).
\end{equation}
The range of $t$ covers every coefficient since $\deg U_z^e\le ne$.
For $b=n+1$ we allow all $0\le t\le M$, padding by zero blocks.

Form a binary vector $V_z$ starting with $1,z_0,\ldots,z_{n-1}$.
For every block include the coefficients of $P_{e,t}(z)$ through
degree $b-1$ and of $U_zP_{e,t}(z)$ through degree $h$.
For $b=1$ the last polynomial has degree at most $n-1$ and we
omit its last zero. We call the coordinates corresponding to
$z_i$ the raw coordinates and write $w_i$ for raw coordinate $i$
of any vector $w$ in this space. Define the mask space
\begin{equation}\label{eq:space}
 \mathcal B=\operatorname{span}_{\F}
       \{V_z+V_0:z\in\F^n\}.
\end{equation}
A vector of $\mathcal B$ costs $\dim\mathcal B$ bits in a fixed
basis. The coordinates used to define $V_z$ need not be independent.

For each label $\rho$ choose a uniform $B_\rho\in\mathcal B$,
independently of all other rows and of $y$. Send
\begin{equation}\label{eq:queries}
 r=(y,(B_\rho)_\rho)\quad\text{to Alice},\qquad
 s=(a,(B_\rho+p_\rho(a)(V_y+V_0))_\rho)\quad\text{to Bob}.
\end{equation}
These are the only queries. For fixed $i$ we can undo the
map $r\mapsto s$ by first recovering $y=i+a$ and then undoing
each translation in $\mathcal B$. Thus the map permutes the
whole query space. In particular, both complete queries are
uniform for every $i$. With $m$ rows, the tape and each query
have length $q=n+m\dim\mathcal B$.

Bob can add $p_\rho(a)V_0$ to his row to form
\begin{equation}\label{eq:full}
 C_\rho=B_\rho+p_\rho(a)V_y,\qquad
 C_{\rho,i}=B_{\rho,i}+p_\rho(a)y_i .
\end{equation}
The second equality gives the masked products in the raw
coordinates. We now use the other coordinates to handle their
corrections.

\subsection{A product with two descriptions}

For any row vector $w$, read the two blocks at $(e,t)$ as
polynomials $P_{e,t}[w]$ and $Q_{e,t}[w]$. These are linear
functions of $w$ with values $P_{e,t}(z)$ and $U_zP_{e,t}(z)$
at $w=V_z$. Form
\begin{equation}\label{eq:section}
 S_{e,t}(y,w)=Q_{e,t}[w]+U_yP_{e,t}[w].
\end{equation}
This polynomial has degree at most $h$ in $Z$. Since
$S_{e,t}(y,V_y)=0$, replacing $B_\rho$ by $C_\rho$ leaves it
unchanged. Consequently a product $H$ of $s_0\le d$ such
polynomials has two descriptions,
\begin{equation}\label{eq:invariant}
 \begin{aligned}
 H&=\prod_{\nu=1}^{s_0} S_{e_\nu,t_\nu}(y,B_{\rho_\nu})\\
  &=\prod_{\nu=1}^{s_0} S_{e_\nu,t_\nu}(y,C_{\rho_\nu})\\
  &=\sum_{j=0}^{s_0} H_j(Z)U_y^j .
 \end{aligned}
\end{equation}
Alice knows $H$ from the first line. Bob can compute all the
$H_j$ by expanding the second line in a formal variable in
place of $U_y$. We use the same $Z$ in every factor and allow
repeated rows. The empty product is one.

Whenever Bob knows a bit $I(s)$, he can account for
$I(s)[Z^c]H$ using his list in \eqref{eq:lists}. Indeed,
\begin{equation}\label{eq:contract}
 I(s)[Z^c]H=\sum_{j=0}^{s_0}\sum_{v=0}^{nd}
 \bigl([Z^v]U_y^j\bigr)\bigl(I(s)[Z^{c-v}]H_j\bigr).
\end{equation}
Bob adds the second factor to position $(j,v)$ of his reply.
The client supplies the first factor. The same list works for all
products with at most $d$ factors, whatever their labels.

\subsection{Multiplying by a mask bit}

We show that multiplying $[Z^c]H$ by a raw coordinate $B_{\rho,i}$
costs just one more factor in $H$. For any $w\in\mathcal B$,
\begin{equation}\label{eq:geometric}
 \sum_{e=0}^{M-1}\sum_t U_y^{M-1-e}Z^{bt}S_{e,t}(y,w)
       =\sum_{i=0}^{n-1}w_i Z^{Mi}.
\end{equation}
To see this, first evaluate the left side on a column $V_z$.
The block formula \eqref{eq:blocks} gives
\begin{equation}
 \begin{aligned}
 \sum_{e,t}U_y^{M-1-e}Z^{bt}S_{e,t}(y,V_z)
 &=\sum_{e=0}^{M-1}U_y^{M-1-e}U_z^e(U_z+U_y)\\
 &=U_z^M+U_y^M\\
 &=\sum_{i=0}^{n-1}(z_i+y_i)Z^{Mi}.
 \end{aligned}
\end{equation}
The middle terms cancel in pairs. The last line uses
$P(Z)^M=P(Z^M)$ for binary polynomials, by repeated squaring.
Adding the evaluations at $V_z$ and $V_0$ cancels $y_i$.
Linearity in $w$ proves \eqref{eq:geometric} on the span.

Suppose $s_0<d$. Since $\deg H\le hs_0<M$, the shifted copies
of $H$ on the right of \eqref{eq:geometric} after multiplication
by $H$ do not overlap. For $0\le c<M$ we obtain
\begin{equation}\label{eq:attach}
 B_{\rho,i}[Z^c]H =
 \sum_{e,t}[Z^{Mi+c}]
   U_y^{M-1-e}Z^{bt}\bigl(H S_{e,t}(y,B_\rho)\bigr).
\end{equation}
Expand the coefficient of each product on the right. Every
summand is a bit depending on $y$ alone times one coefficient of
$H S_{e,t}(y,B_\rho)$. We put the bit into the next function of
$y$ and keep only the product in parentheses. Thus the large
power of $U_y$ outside the parentheses does not increase the
degree of the product we keep.

The identity holds for any polynomial $H$ of degree below $M$,
so $H$ may already use the same row $B_\rho$. Each new product
has the two descriptions in \eqref{eq:invariant} for \emph{every}
$y$. We may therefore apply \eqref{eq:attach} repeatedly, even
if later computations change the function of $y$ multiplying a
coefficient.

\section{Moving one factor at a time}\label{sec:move}

We give the simpler construction first. It assigns a separate
mask row to every coefficient of a range of powers of $W$.
This lets us remove one bit of $a$ at each step. The products
of masks created along the way fit into \eqref{eq:invariant}.

\begin{lemma}[Sequential construction]\label{lem:first}
For every $N$ there is a two-server PIR protocol of the form
\eqref{eq:protocol} with $2q+\ell+k=O(n^{13})$.
\end{lemma}

\subsection{Combining coefficients}

If $Q$ is a power of two and $0\le v<Q$ with $\deg W^e<Q$, then
\begin{equation}\label{eq:digit}
 ([T^v]W^e)([T^u]W^{e'})
      =[T^{v+Qu}]W^{e+Qe'} .
\end{equation}
Indeed, $W^{Qe'}=W(T^Q)^{e'}$, so consecutive copies of $W^e$
are spaced $Q$ positions apart. We call $[T^v]W^e$ a factor
of power $e$. We keep the pair $(e,v)$ as part of the description. Thus the
power always refers to the chosen representation.

Take $L=n$, $d=n^2$ and $b=1$ in \Cref{sec:carry}. Let $Q$ be
the least power of two greater than $n^2$ and put $E_0=n+Q$.
Use one row for each pair $(p,j)$ with $0\le p\le E_0$ and
$0\le j\le nE_0$, with
\begin{equation}\label{eq:manyrows}
 p_{(p,j)}(a)=[T^j]W^p .
\end{equation}
By \eqref{eq:digit} we can multiply any entry of Alice's list
by any bit $a_j=[T^j]W$ and obtain a factor of power at most
$E_0$. We next show how to bring that power back down to $L$.

\subsection{A cancellation on one bit}

Fix a factor $A=[T^v]W^E$ with $E\le E_0$ and a function
$f_0\colon\F^n\to\F$. We want a bit $I_A[f_0](s)$ known to
Bob such that
\begin{equation}\label{eq:move}
 A f_0(y)=I_A[f_0](s)+
    \sum_\lambda A_\lambda f_\lambda(y)
                  \prod_{(\rho,i)\in \mathcal I_\lambda}B_{\rho,i}.
\end{equation}
Here each $A_\lambda$ has power at most $L$, and $\mathcal I_\lambda$
is a list of at most $n$ pairs, with repetitions allowed.
We call the sum the correction. We choose $I_A$ linear in
$f_0$ and take $I_A[1]=A$ with zero correction.

Every binary function has a unique multilinear expansion.
Indeed the point indicators are products of bits and their
complements, so the $2^n$ squarefree monomials span a space of
dimension $2^n$. We can therefore work on a single monomial
$\prod_{i\in S}y_i$. For each of its bits introduce two lists
of polynomials $X_{i,p}$ and $Y_{i,p}$, known respectively to
Alice and Bob. Take $X_{i,0}=y_i$, $Y_{i,0}=0$ and, for
$1\le p\le E_0$, take
\begin{equation}\label{eq:slots}
 X_{i,p}=\sum_{j=0}^{nE_0}B_{(p,j),i}T^j,\qquad
 Y_{i,p}=\sum_{j=0}^{nE_0}C_{(p,j),i}T^j .
\end{equation}
By \eqref{eq:full}, $Y_{i,p}=X_{i,p}+y_iW^p$ even at $p=0$.
For any two available powers $p$ and $p+\delta$ with $\delta>0$,
the two extra terms cancel in
\begin{equation}\label{eq:fixed}
 W^\delta X_{i,p}+X_{i,p+\delta}
   =W^\delta Y_{i,p}+Y_{i,p+\delta}.
\end{equation}
Bob thus computes the left side from $W$ and his two $Y$ entries.

Order the bits in $S$. We start with $W^E\prod_{i\in S}y_i$.
At an intermediate step the first remaining bit $i$ has an
entry $X_{i,p}$, initially at $p=0$. Let $P$ denote the product
of the other remaining bits. For $e\ge\delta$, write
\begin{equation}\label{eq:jump}
 \begin{aligned}
 W^e X_{i,p}P
 &= (W^\delta X_{i,p}+X_{i,p+\delta})\,W^{e-\delta}P\\
 &\quad + W^{e-\delta}X_{i,p+\delta}P .
 \end{aligned}
\end{equation}
In the first term we remove the bit and apply the procedure to
$W^{e-\delta}P$. The multiplier in parentheses can be used
on Bob's part by \eqref{eq:fixed}. On the correction we use
its left-hand expression and distribute. In the second term we
advance the same bit to $p+\delta$. Both calls use a smaller
exponent of $W$. With no bits left, Bob knows $W^e$ and there
is no correction. If bits remain but $e<\delta$, keep the
whole expression as a correction.

\subsection{The cost of unit steps}

First use $\delta=1$. The sum $e+p$ never increases, so all
required powers are available. With $m'>0$ bits remaining,
each correction after expansion has an explicit power of $W$
strictly below $m'$ and at most one $X$ entry per remaining
bit. To prove this, induct on $e$. At $e=0$ the claim holds.
An advance preserves the bit count. Removing the first bit
leaves $m'-1$ bits, and the multiplier in \eqref{eq:jump} adds
at most one power and one entry. When $m'=1$ the call with no
bits left has no correction.

Take $[T^v]$ of the resulting identity. Bob's contribution
gives $I_A$ on the monomial. In each correction, expanding the
coefficient of a product selects one coefficient of the
explicit power of $W$ and one coefficient per $X$ entry.
The latter is zero, a bit of $y$ or a raw mask bit. Thus
\eqref{eq:move} holds with at most $|S|$ mask bits on this
monomial. Extending by linearity proves the identity for $f_0$.
The same reasoning applies to shifted rows even when two
entries refer to the same mask.

\subsection{From the identity to a protocol}

Expand $f(a+y)$ in multilinear monomials in $a$ with coefficients
depending on $y$. Maintain a sum of terms
\begin{equation}\label{eq:firstterms}
 \Bigl(\prod_{j\in J_0}a_j\Bigr) A_0 f_0(y)[Z^c]H ,
\end{equation}
where $A_0$ is an entry of Alice's list. Initially $A_0=1$,
$H=1$ and $c=0$. If $J_0$ is empty, Alice knows the multiplier
of $A_0$ and adds it to her reply. Otherwise choose $j\in J_0$
and combine $a_j A_0$ into a factor $A$ by \eqref{eq:digit}.
Apply \eqref{eq:move} to $A f_0(y)$. Bob accounts for
$I_A[f_0](s)$ times the remaining bits of $a$ and $[Z^c]H$
by \eqref{eq:contract}. In each correction use \eqref{eq:attach}
once per mask bit. We recover terms of the form
\eqref{eq:firstterms} with $j$ removed and at most $n$ more
factors in $H$. There are at most $n$ steps on any branch,
so $d=n^2$ suffices.

These steps describe a finite expansion that we may fix before
either query arrives. Both servers know the functions in the
expansion. For instance, Alice can use $f_0(y)$ and Bob can
use the coefficients of $f_0$ without knowing $y$. No step
requires either server to know the other's share. To ensure
linearity in $D$, fix replies separately for each database
that is one at a single index and zero elsewhere. For general
$D$ each server sums these replies weighted by the corresponding
database bits. The lists \eqref{eq:lists} are independent of
$D$, so the decoded sum is $f(a+y)=D_i$ for every $i,r,D$.
We use this same linear extension below.

For $b=1$ we have $M=O(n^3)$. There are $M(nM+1)$ blocks
and each uses $n+1$ coordinates. Hence the mask space has
dimension $O(n^8)$. The number of rows in \eqref{eq:manyrows}
is $O(n^5)$ since $E_0=O(n^2)$. The cost is therefore
\begin{equation}
 \begin{aligned}
 2q+\ell+k
 &=2\bigl(n+(E_0+1)(nE_0+1)\dim\mathcal B\bigr)
     +(n+1)(n^2+1)+(n^2+1)(n^3+1)\\
 &=O(n^{13}).
 \end{aligned}
\end{equation}
This proves \Cref{lem:first}.\qed

\section{Using only one row per address bit}\label{sec:dyadic}

We now start the proof of \Cref{th:main}. The sequential
construction spends $O(n^5)$ rows to allow every unit step
in \eqref{eq:jump}. With just $n$ rows we can still advance
from zero to one and then double the power at each step.
The correction can now have high power. We show that applying
the same procedure again reduces that power.

\subsection{Steps by powers of two}

Take $L=4n$ and $b=n+1$. We fix $d$ in \Cref{sec:cost}.
Use \eqref{eq:queries} with just $n$ labels $0\le j<n$
and $p_j(a)=a_j$. For $p=1,2,4,8,\ldots$ replace
\eqref{eq:slots} by
\begin{equation}\label{eq:sparse}
 X_{i,p}=\sum_{j=0}^{n-1}B_{j,i}T^{pj},\qquad
 Y_{i,p}=\sum_{j=0}^{n-1}C_{j,i}T^{pj}.
\end{equation}
Keep $X_{i,0}=y_i$ and $Y_{i,0}=0$. Since $W(T^p)=W(T)^p$
for each positive power used here, we still have
$Y_{i,p}=X_{i,p}+y_iW^p$. Thus the cancellation
\eqref{eq:fixed} holds with step $\delta=1$ at $p=0$ and
$\delta=p$ at $p>0$. Changing $p$ changes only where we put
the coefficients of the row polynomials.

For a factor $A=[T^v]W^E$, the new rule gives
\begin{equation}\label{eq:residual}
 I_A[f_0](s)=A f_0(y)+D_A[f_0](a,r),\qquad D_A[1]=0 .
\end{equation}
The correction $D_A$ has the same product form as the sum in
\eqref{eq:move}, with a new power bound. On a squarefree
monomial of degree $m'$, each summand uses at most $m'$ mask
bits and one factor of power at most $\lfloor(E+m')/2\rfloor$.
This power may exceed $L$. As before, both maps are linear in
the function $f_0$.

\subsection{The remaining power}

We prove the bound before taking coefficients. With $m'>0$
bits left and current power $p$ on the first bit, every
correction for $W^e X_{i,p}P$ has explicit power at most
$(e+p+m')/2$. We induct on $e$. If $e<\delta$, the whole
term is a correction. Its explicit power is $e$, and
$e<\delta\le p+1$ gives $e\le p$. Otherwise apply
\eqref{eq:jump}. Advancing preserves $e+p$. Removing a bit
starts the next one at zero, and the multiplier can add at
most $\delta$ to the explicit power. Hence the new bound is
\begin{equation}
 \frac{e-\delta+m'-1}{2}+\delta
 =\frac{e+\delta+m'-1}{2}
 \le\frac{e+p+m'}{2}.
\end{equation}
If no bits remain there is no correction. As in the unit step proof,
there is at most one $X$ entry per bit. Starting at
$p=0$ and extracting the desired coefficient proves the claim.

For example, take $n=2$ and $E=31$ and consider one bit $y_i$.
The successive powers $p$ are $0,1,2,4,8,16$. At $p=16$ the
remaining exponent is $15$, too small for another doubling.
The identity reduces to
\begin{equation}
 W^{31}y_i=W^{15}Y_{i,16}+W^{15}X_{i,16}.
\end{equation}
Bob knows the first term. In a coefficient of the second term,
the power $15$ still exceeds $L=8$. We can apply the rule
again to that factor after including the mask bit in $H$.

\subsection{Pairing low powers}

Call a factor low if its power is at most $L$ and high otherwise.
Let $Q$ be the least power of two greater than $nL$ and put
\begin{equation}\label{eq:cap}
 E_* = L(1+Q),\qquad J=1+\lfloor\log E_*\rfloor .
\end{equation}
Two low factors combine by \eqref{eq:digit} into one factor
of power at most $E_*$. We may drop any identically zero term,
so the first coefficient index is at most $nL<Q$. A correction
on the combined factor leaves just one factor. A correction on
a high factor of power $E$ leaves one with power $E'$ satisfying
\begin{equation}\label{eq:halve}
 E'\le\left\lfloor\frac{E+n}{2}\right\rfloor,\qquad
 E'-n\le\frac{E-n}{2}.
\end{equation}
Thus at most half the excess over $n$ remains. All powers stay at
most $E_*$. We can keep combining low factors and reducing high
ones until at most one low factor remains. To keep the number
of new factors in $H$ small, we need to do many of these
operations in one step.

\section{Reducing several powers at once}\label{sec:groups}

Applying \eqref{eq:residual} separately to $g$ groups could
introduce $ng$ mask bits in one step. We will use at most
$n+g-1$. We also need at least half the groups to contribute
a correction whenever we continue. The idea of using a decoder
to cancel terms with few errors occurs in the characteristic-two
construction of Ball, Podolskii and Prior~\cite{BPP}. Here we
repeat a whole word and use a decoder whose degree grows
additively in the word length and the number of copies.

\subsection{A low-degree majority decoder}

For every $g\ge1$ and $f_0\colon\F^n\to\F$ there is a multilinear
polynomial $P$ of degree at most $n+g-1$ on $g$ words such that
\begin{equation}\label{eq:majority}
 P(z_1,\ldots,z_g)=f_0(y)
 \quad\text{if more than half of the words equal }y .
\end{equation}
We prescribe no value in a tie. Taking a separate majority
for every bit and multiplying the results could cost degree
$ng$. Instead, when a term in the polynomial certifies that two
words disagree, we can discard both words for the rest of that
term. At most one of them equals $y$, so a strict majority of
correct words survives.

It suffices to decode one squarefree monomial in $y$. For its
first bit let $x_i$ be the corresponding bit of word $i$ among
the remaining words. Expand the strict majority of these bits
in the following basis. For every subset $S$ of the remaining
positions, pair its elements in a fixed order, leaving at most
one singleton. Use the polynomial
\begin{equation}\label{eq:basis}
 \prod_{(i,j)\ {\rm paired}} x_i(1+x_j)
       \prod_{i\ {\rm single}}x_i .
\end{equation}
Its only term of degree $|S|$ is $\prod_{i\in S}x_i$.
All other terms use proper subsets of $S$. This triangular
change of basis gives an expansion of every binary function
of the bits, in particular their majority.

In each term of this expansion, discard the paired positions
and multiply by the recursively decoded product of the
remaining bits on the surviving words. Set the recursive value to
zero when no words survive and to one for the empty product on
a nonempty set of words.
On an input with a strict majority of copies of $y$, every
nonzero basis term certifies a disagreement in each pair.
There is then at least one survivor and the recursive value
is correct by induction. Summing gives the desired first bit
times the remaining product. On any branch with a nonzero
polynomial we use at most $g-1$ paired positions in total and
at most one singleton per bit of $y$. This proves the degree
bound. Replacing positive powers of bits by the bits themselves
can only decrease the degree.

\subsection{Why few corrections cancel}

Our terms now have the form
\begin{equation}\label{eq:term}
 \Bigl(\prod_{\nu=1}^t A_\nu\Bigr)f_0(y)[Z^c]H,\qquad t\le n ,
\end{equation}
where each $A_\nu$ is a factor of power at most $E_*$. Initially
expand $f(a+y)$ in the bits of $a$ as before, viewing each bit
as a factor of power one. Again $H=1$ and $c=0$ at the start.

Make each high factor a group of its own. Pair the low factors
and leave at most one low factor aside. Write $g$ for the
number of groups and $A'_j$ for the factor representing group
$j$, combining each pair by \eqref{eq:digit}. If $g=0$, Alice
can account for the term using her list, which includes one.
Otherwise put $I_j=I_{A'_j}$ and $D_j=D_{A'_j}$ as in
\eqref{eq:residual}. We apply one map $I_j$ to each word of
the decoder $P$ in \eqref{eq:majority}. On a product
$\prod_{j=1}^g f_j(z_j)$ this means
\begin{equation}\label{eq:tensor}
 \left(\bigotimes_{j=1}^g I_j\right)
 \left[\prod_{j=1}^g f_j(z_j)\right]
       =\prod_{j=1}^g I_j[f_j](s).
\end{equation}
Extend linearly on the squarefree monomials, which form a basis.
Distributing the expansions of the $f_j$ shows that the formula
holds for arbitrary functions of the individual words. Bob
knows this value on $P$ since all the maps use his actual query
$s$. The words $z_j$ are formal variables and require no new queries.

At fixed queries, write $\operatorname{ev}_y$ for evaluation
at $y$ and expand every $I_j=A'_j\operatorname{ev}_y+D_j$.
For a subset $S$ of the groups let $R_S$ be the contribution
with $D_j$ used precisely on $S$. With no corrections we get
\begin{equation}
 R_\varnothing=\Bigl(\prod_j A'_j\Bigr)P(y,\ldots,y)
              =\Bigl(\prod_j A'_j\Bigr)f_0(y).
\end{equation}
If $0<2|S|<g$, first evaluate the words outside $S$ at $y$.
The resulting function of the words in $S$ is constant by
\eqref{eq:majority}. It is therefore killed by the remaining
maps since each $D_j[1]=0$. We conclude that
\begin{equation}\label{eq:group}
 \Bigl(\prod_j A'_j\Bigr)f_0(y)
   =\left(\bigotimes_j I_j\right)[P]+\sum_{2|S|\ge g} R_S .
\end{equation}
The cancellation holds for every fixed choice of all rows.
It needs no independence between the uses of a row.

\subsection{Restoring the form of a term}

Multiply \eqref{eq:group} by the factor left aside, if any,
and $[Z^c]H$. Bob accounts for the first term using
\eqref{eq:contract}. For each remaining $S$, expand $P$ in
monomials \emph{before} applying the maps. A monomial using
$m_j$ bits of word $j$ contributes at most $m_j$ new mask
bits at that group by \eqref{eq:residual}. In total it uses
at most
\begin{equation}
 \sum_{j=1}^g m_j\le n+g-1\le 2n .
\end{equation}
Include these mask bits in $H$ one at a time by \eqref{eq:attach}.
All other multipliers depending on $y$ alone go into the new
function $f_0$. Outside $S$ keep the original factors, including
both members of any pair. On $S$ keep the single factor from
the correction. Thus every new term has the form \eqref{eq:term}
with at most the previous number of factors $A_\nu$.

\section{Counting the bits}\label{sec:cost}

We bound the number of reductions along one branch of
\eqref{eq:group}. This determines how many factors we have to
allow in $H$. We then count the mask coordinates and the two
lists of decoding weights.

\subsection{The number of reductions}

Recall the power limit $E_*$ and its bit length $J$ from
\eqref{eq:cap}. Give a factor of power $E$ the integer weight
\begin{equation}
 w(E)=2J+
 \begin{cases}
 0,& E\le L,\\
 1+\lfloor\log(E-n)\rfloor,& E>L .
 \end{cases}
\end{equation}
Every weight lies between $2J$ and $3J$. A correction on a low
pair replaces weight $4J$ by at most $3J$. On a high singleton
it saves at least one, since \eqref{eq:halve} removes at least
one binary digit of the excess if the factor stays high.

Let $w$ be the sum of the weights in a nonterminal term.
There are $g\ge1$ groups. We have $t\le 2g+1\le 3g$, including
the possible unpaired low factor. Every continuing term has
at least $g/2$ corrections. Its new weight $w'$ thus satisfies
\begin{equation}
 w-w'\ge \frac g2\ge\frac{t}{6}\ge\frac{w}{18J}.
\end{equation}
At each step at least a $1/(18J)$ fraction of the weight
disappears. After $18J$ steps at most half remains, since
$(1-1/u)^u\le1/2$ for integers $u\ge2$ by the binomial
expansion of $(1+1/(u-1))^u$.

Initially the weight is at most $3Jn<2^{4J}$, using
$n<2^J$, $J<2^J$ and $3\le 2^{2J}$. Hence we may take
\begin{equation}\label{eq:depth}
 R=(18J)(4J),\qquad d=2nR .
\end{equation}
After $R$ reductions a continuing branch would have integer
weight below one. This is impossible for a nonterminal term.
Each reduction adds at most $2n$ factors to $H$, so the bound
$d$ holds everywhere, including during the last reduction.

\subsection{Queries and replies}

Since $L=4n$ and $Q\le 2nL$, the power limit $E_*$ is
$O(n^3)$. Thus $J=O(\log n)$ and $d=O(n\log^2 n)$.
For block length $b=n+1$ we have $h=2n$, so
$M\le 4nd$. Each of the $M(M+1)$ blocks uses $n+1$ coefficients
of $P_{e,t}$ and $2n+1$ of $U_zP_{e,t}$. It follows that
\begin{equation}
 \begin{aligned}
 \dim\mathcal B
 &\le n+1+M(M+1)(3n+2)\\
 &=O(n^3d^2)\\
 &=O(n^5\log^4 n).
 \end{aligned}
\end{equation}
There is one row for each bit of $a$. The queries in
\eqref{eq:queries} and the lists in \eqref{eq:lists} give
\begin{equation}\label{eq:lengths}
 \begin{aligned}
 q&=n+n\dim\mathcal B=O(n^6\log^4 n),\\
 \ell&=(L+1)(nL+1)=O(n^3),\\
 k&=(d+1)(nd+1)=O(n^3\log^4 n).
 \end{aligned}
\end{equation}
All four lengths are fixed, so the worst-case sum is
$2q+\ell+k=O(n^6\log^4 n)$.

The reductions take place in the local computations of the
servers. The client sends the two complete queries once, as
in \eqref{eq:queries}. Every step preserves the sum of the
decoded contributions and the remaining terms, for every
choice of $a,y$ and the masks. When the expansion ends the
client thus obtains $f(a+y)$. Extending the answers linearly
from the point databases as in \Cref{sec:move} proves
\Cref{th:main}.\qed

\section{One server returns a bit}\label{sec:one}

We prove \Cref{th:bit} by applying \Cref{lem:first} twice.
We use its polynomial bound to keep the arithmetic simple.
The first application gives an outer protocol on the original
database. In the second, the addresses are possible queries to
Bob. The point is to make Bob's part of each inner decoding a
bit he can compute himself. He can then sum all those bits
before answering.

\subsection{Selecting an inner query}

Write $\mathcal R$ for
the $2^q$ possible outer queries and let $s=\tau_i(r)$. For
each position $j$ in Bob's outer reply, form the table
\begin{equation}
 d_j(x)=G_D(x)_j,\qquad x\in\mathcal R .
\end{equation}
Both servers can construct this whole table from $D$, without
knowing which query the other receives. Liu~\cite{Liu} uses such
tables to split one server into two. Here we keep both original
servers and use a bit known to Alice to select her inner
query. We need to recover
$v_j(r)d_j(s)$. Alice knows the bit $v_j(r)$ and Bob knows
the address $s$.

Use an inner protocol for a table $d$ indexed by $\mathcal R$.
Write $p$ for its query length, $h'$ and $m'$ for its answer
lengths, and $\sigma_s$ for its permutation at address $s$.
For any inner seed $z$ and $t=\sigma_s(z)$, write its recovery
formula as
\begin{equation}\label{eq:inner}
 \alpha(t)\cdot A_d(z)+\beta(z)\cdot B_d(t)=d(s).
\end{equation}
Bob can compute the first summand from $s,z$ and the table.
Alice will either cancel that summand or supply the second
one, according to her bit.

Choose the $p$-bit strings $P_j$ independently and uniformly,
independently of $r$. Put $b_j=v_j(r)$ and set
\begin{equation}\label{eq:select}
 z_j=
 \begin{cases}
 P_j,& b_j=0,\\
 \sigma_s^{-1}(P_j),& b_j=1 ,
 \end{cases}
 \qquad t_j=\sigma_s(z_j).
\end{equation}
The client sends $(r,(P_j)_j)$ to Alice and $(s,(z_j)_j)$ to
Bob. These queries are simultaneous. The first is uniform.
At fixed $i$ we can undo the entire transformation. Recover
$r=\tau_i^{-1}(s)$, compute all $b_j$ and set $P_j=z_j$ for
$b_j=0$ and $P_j=t_j$ for $b_j=1$. The second complete query
is therefore uniform as well.

\subsection{Answers and decoding}

Bob returns the single bit
\begin{equation}
 \sum_{j=1}^k \alpha(t_j)\cdot A_{d_j}(z_j).
\end{equation}
Alice returns $F_D(r)$ and, for each $j$, the two blocks
\begin{equation}\label{eq:gate}
 \bigl((1+b_j)A_{d_j}(P_j),\ b_j B_{d_j}(P_j)\bigr).
\end{equation}
The client uses weights $u(s)$ for $F_D(r)$ and
$(\alpha(t_j),\beta(z_j))$ for the two blocks. These weights
depend only on Bob's query. If $b_j=0$, the first block
cancels the corresponding summand of Bob's bit. If $b_j=1$,
the second block completes \eqref{eq:inner}. Adding Bob's
bit to the weighted reply of Alice gives
\begin{equation}
 \begin{aligned}
 u(s)\cdot F_D(r)+\sum_j b_j d_j(s)
 &=u(s)\cdot F_D(r)+v(r)\cdot G_D(s)\\
 &=D_i .
 \end{aligned}
\end{equation}
The equality holds on every tape. Both replies are linear
in $D$ by composition of linear maps.

\subsection{The four lengths}

Each query has $q+kp$ bits. Alice sends $\ell+k(h'+m')$ bits
including the zero blocks. We may use address length $q+2$
for the inner table since it has $2^q$ entries. By
\Cref{lem:first}, $2q+\ell+k=O(n^{13})$ and
$2p+h'+m'=O((q+2)^{13})=O(n^{169})$. The total is
\begin{equation}
 \begin{aligned}
 2(q+kp)+\ell+k(h'+m')+1
 &=2q+\ell+1+k(2p+h'+m')\\
 &=O(n^{13})+O(n^{13})O(n^{169})\\
 &=O(n^{182}).
 \end{aligned}
\end{equation}
The table $d_j$ can be enormous, but neither server sends it.
Only the four messages above enter the cost. This proves
\Cref{th:bit}.\qed

\section*{Disclosure of AI use}

OpenAI's Codex
(GPT-6.3 Astra) did almost all of the work. It found the
constructions, developed the proofs, drafted the paper and wrote
the Lean formalization \newline (\url{https://github.com/kevinbogner/polylog-PIR}).

\providecommand{\etalchar}[1]{$^{#1}$}

\end{document}